\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[width=6.25in,height=8.95in,headheight=15pt,headsep=15pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,fancyhdr,xcolor}
\definecolor{ink}{HTML}{173F56}
\usepackage[colorlinks,allcolors=ink,bookmarks=false,pdftitle={The Algebraic Complexity of Randomized Source Withdrawal},pdfauthor={Jouni Helminen}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\DA}{\mathbf{DA}}
\newcommand{\sr}{\operatorname{srank}}
\newcommand{\mc}{\operatorname{mc}}
\newcommand{\cost}{R^{\to}_{\varepsilon}}
\newcommand{\calD}{\mathcal D}
\newcommand{\calT}{\mathcal T}
\newcommand{\prof}{\mathcal P}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\del}[2]{#1{\setminus}#2}
\newcommand{\ii}{\mathsf i}
\newcommand{\jj}{\mathsf j}
\newcommand{\kk}{\mathsf k}

\newcommand{\bits}{1-H_2(\eps)}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} The Algebraic Complexity of\\[3pt] Randomized Source Withdrawal\par}
\vspace{12pt}
{\large Jouni Helminen}\par
\smallskip
Independent Researcher, Finland
\end{center}
\begin{abstract}
Alice sees a word whose letters carry source names. Bob names at most $k$ sources to erase and asks for the output of a fixed automaton on the surviving word. For fixed positive $k$, constant public-coin one-way cost, bounded sign-rank and bounded margin complexity all characterize the variety $\DA$ of the minimal machine. The complementary lower bounds are linear, linear and square-root in the number of sources. The proof converts deletion protection into sparse dependence and then into a polynomial sign representation in the query names.

For group products, a conditional entropy argument preserves a fraction $\bits$ of the exact profile information at every budget. For quaternion signs and two deletions the sign-rank equals the number of queries, and the margin complexity is its square root. Keeping only the first occurrence of each axis changes ordinary storage from three bits to four but reduces randomized withdrawal from quadratic to constant space at budget two. We give tight bounds for the gate also when the budget grows.
\end{abstract}

\section{Introduction}
An event may belong to a source that appears many times, at arbitrary distances in a stream. Suppose that after processing the stream we learn that one source should have been absent. Even a two-state parity machine poses a problem. Its final bit says nothing about the parity contributed by that source. In contrast, for a machine recording whether an event ever occurred, two distinct witnesses suffice. With public randomness even the names of the witnesses can be replaced by short fingerprints.

The distinction persists for noncommutative machines. Consider multiplying signed quaternion units in arrival order. Two source names can control the sign of a commutator. Now ignore every occurrence of an axis after its first appearance. The order of the three accepted axes still matters, yet only a few candidate events can influence the answer after deletion. Here are the resulting costs in bits for two deletions and fixed error in $(0,1/2)$.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Product rule & Ordinary state & Exact withdrawal & Randomized withdrawal\\
\midrule
All events & $3$ & $\Theta(n^2)$ & $\Theta(n^2)$\\
First per axis & $4$ & $\Theta(\log(n+1))$ & $\Theta(1)$\\
\bottomrule
\end{tabular}
\end{center}
The extra bit measures the change in minimal state width for two different functions. Merely enlarging the memory of a machine computing the original product cannot remove its lower bound.

\subsection{Model and scope}
All logarithms are binary. Write $[n]=\{1,\ldots,n\}$ and
$\calD_{n,k}=\{R\subseteq[n]: |R|\le k\}$, where $1\le k\le n$.
A history $w$ is any finite word over $[n]\times\Sigma$. Write $\del{w}{R}$ for the sequence after removing all events tagged in $R$, suppressing tags when evaluating a word. Unused names are legal. The history is fixed independently of any random tape. Each query is answered from the original summary, with no changes to later events and no access to the original word.

A deterministic Moore machine $A=(Q,q_0,\Sigma,\delta,o)$ has finite output alphabet $Y$ and right action $q\cdot u$. Write $[u]$ for its transformation, with multiplication in reading order, and $M$ for the transition monoid. Remove unreachable states and identify two states exactly when every suffix gives the same output. Throughout, $M$ is computed \emph{after} this minimization for the specified output.

For binary output use the output itself as a sign. For general output fix a finite separating family of signs on $Y$, for instance all singleton tests. Let $\calT$ consist of the distinct maps
\[
 t: q\longmapsto b(o(q\cdot u)),\qquad u\in\Sigma^*,\quad b\text{ a chosen test}.
\]
This finite set separates states. The withdrawal matrix is
\begin{equation}\label{matrix}
 W_{A,n,k}(w;(R,t))=t(q_0\cdot(\del{w}{R})),\qquad R\in\calD_{n,k},\quad t\in\calT .
\end{equation}
Keep one copy of each row. The same definition works with any fixed separating family on $Q$. For the regular action with full product output one can write $W_{M,n,k}$, but a particular numerical matrix generally depends on the action and the tests. We distinguish matrices with a single specified readout and no suffix explicitly.

Alice sends a fixed-width message to Bob, who knows the query. Public coins are independent of the inputs and available for random access at no charge. The cost $\cost$ is the minimum bit width with error at most $\eps$ for \emph{each} history and query, where $0<\eps<1/2$ is fixed unless specified. Random coins private to either party can be made public. We do not require one tape to answer all queries correctly. A streaming summary must moreover update online. Its persistent bits give a one-way message, so every communication lower bound applies to streaming. A deterministic summary answers all queries exactly.

For a sign matrix $W$, $\sr(W)$ is the least real rank of a matrix $B$ with $W_{ij}B_{ij}>0$ everywhere. We use reciprocal margin
\[
 \mc(W)=\inf\bigl\{(\max_i\|u_i\|_2)(\max_j\|v_j\|_2):
 W_{ij}\langle u_i,v_j\rangle\ge1\ \text{for every }i,j\bigr\}
\]
in unrestricted finite dimension. Restriction to a submatrix cannot increase either measure. Neither changes on adjoining copies or negatives of existing rows, by copying or negating the realizing rows or vectors.

\subsection{Relation to prior work}
Sch\"utzenberger's unambiguous products \cite{schutz} and the survey of Tesson and Th\'erien \cite{diamonds} give the algebraic background for $\DA$. The communication problem of Tesson and Th\'erien \cite{tt} splits the input word between players. Here the entire word belongs to Alice and Bob controls a retrospective projection. We use the deterministic protection and obstruction ideas and the group profile count of \cite{exact}. We supply proofs of these ingredients, including a direct normal form on the deletion ball. The new steps are the randomized and geometric classifications, the conditional information bound, and the sharp comparison of the two quaternion rules.

The matrix measures belong to the framework of Forster \cite{forster}, Linial and coauthors \cite{lmss,ls} and related work on communication lower bounds \cite{sherstov}. Our hard submatrices contain every sign row up to negation. This special structure gives elementary exact bounds, stronger for sign-rank than the general spectral estimate here. We give the classical information argument underlying the random access bound of Nayak \cite{nayak}. No quantum communication assumption is needed.

\section{A common boundary for three measures}
For an idempotent $e$ let $M_e$ be generated by the divisors of $e$, namely the $x$ with $e\in MxM$. We use the standard local definition \cite{diamonds}
\begin{equation}\label{da}
 M\in\DA \quad\Longleftrightarrow\quad e M_e e=\{e\}\quad\text{for every }e^2=e.
\end{equation}

\begin{theorem}[Fixed-budget dichotomy]\label{main}
Fix $A$, $k\ge1$ and $0<\eps<1/2$. As $n\ge k$ varies, the following are equivalent.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item $M\in\DA$.
\item $\cost(W_{A,n,k})$ is bounded.
\item $\sr(W_{A,n,k})$ is bounded.
\item $\mc(W_{A,n,k})$ is bounded.
\end{enumerate}
In the second condition one may instead require bounded streaming space or ask for the full final output or state. Outside $\DA$, for $n\ge2$, the three lower bounds in order are
\[
 (\bits)(n-1),\qquad n-1,\qquad \sqrt{n-1}.
\]
They hold even using singleton deletions and a single fixed test. Constants on the bounded side may depend on the machine, budget and, for communication, error.
\end{theorem}

A toggle with constant output minimizes to one state. Its original group would give the wrong prediction. For a lone binary observable minimize for that observable, since a constant test always gives a constant matrix. The proof absorbs a fixed suffix into the histories, so the boundary also holds for separating output tests without continuations.

\subsection{Protection and sparse dependence}
\begin{lemma}[Protection]\label{protect}
If $M\in\DA$, each history admits a set of at most $b=2(2^{|M|-1}-1)$ protected names whose joint survival preserves its transformation under arbitrary other deletions.
\end{lemma}
\begin{proof}
Write $I(m)=MmM$. Induct on the maximum number $d$ of strict enlargements of $I(m)$ in a chain of principal ideals, where $m=[w]$. We prove the bound $2(2^d-1)$. If $I(m)=M$, every letter divides $1$, and \eqref{da} at $1$ makes every such letter the identity.

Otherwise let $p$ end the shortest prefix and $q$ start the shortest suffix whose ideals equal $I(m)$. All prefix and suffix ideals contain $I(m)$. If $p\ge q$, protect position $p$ and recurse on both sides. The left piece is shorter than the chosen prefix and the right piece shorter than the chosen suffix, so both ideals strictly enlarge. Protecting a position means protecting its source.

If $p<q$, protect $p,q$ and recurse on the pieces strictly before $p$ and strictly after $q$. Write $m=l z r$ for the chosen prefix, intervening word and chosen suffix in $M$. The outside factors $l,r$ are now fixed. We claim $l=m y$ and $r=t m$ for some $y,t$. Indeed $l=a m c=a l h$ with $h=zrc$, hence $l=a^j l h^j$ for all $j\ge1$. Take $j$ with $a^j$ idempotent (powers in a finite monoid are eventually periodic). Then $a^j l=l$, so $l=l h^j=m c h^{j-1}$. Reversing products gives the other claim.

Thus $m=m x m$ with $x=yzt$, and $e=m x$ is idempotent with $e m=m$. Each of $m,y,t$ and every letter of the middle word divides $e=m y z t$. For every surviving middle product $z'$, equation~\eqref{da} gives
\[
 l z' r=m y z' t m=e(m y z' t)e m=e m=m.
\]
Two positions and two recursive sets suffice, and $d\le |M|-1$.
\end{proof}

\newpage\begin{lemma}[A common support]\label{support}
For each history $w$ there is $S=S(w)$ with $|S|\le s=\sum_{j=1}^k b^j$ such that $[\del{w}{R}]=[\del{w}{(R\cap S)}]$ for every legal $R$.
\end{lemma}
\begin{proof}
At budget zero take the empty set. Otherwise put the protected set $B$ into $S$, and for each $i\in B$ include the support at budget $k-1$ of the history with $i$ removed. If $R$ misses $B$, protection applies to both deletions. If $i\in B\cap R$, both residual queries agree on the support of the $i$-child. Induction proves equality and the size bound.
\end{proof}

\subsection{Three upper bounds}
\paragraph{Public randomness.}
Choose a uniform public map $h:[n]\to[L]$ with $L=\max(1,\lceil kb/\eps\rceil)$. Maintain the state for every subset of at most $k$ buckets deleted, skipping each event precisely in the entries containing its bucket. This costs at most
$\lceil\log |Q|\rceil\sum_{j=0}^{\min(k,L)}\binom Lj$ bits. For $R$ use the entry $h(R)$. In the already filtered history $\del{w}{R}$ fix a protected set of surviving names, independently of $h$. Extra deletions cannot matter unless some protected name collides with a name in $R$, an event of probability at most $kb/L$. This argument needs no guarantee for a query selected after seeing the tape.

\paragraph{Bounded norms.}
For row $w$ and test $t$ define $f_t(U)=t(q_0\cdot(\del{w}{U}))$ on all $U\subseteq S$, including larger sets than the budget permits. Set
\[
 c_t(T)=\sum_{U\subseteq T}(-1)^{|T|-|U|} f_t(U).
\]
Summing over $T\subseteq R\cap S$ cancels every term except $f_t(R\cap S)$. Index vectors by $(t,T)$ for $T\subseteq[n]$, $|T|\le k$. The row stores $c_t(T)$ when $T\subseteq S$ and zero otherwise. The column $(R,t)$ has ones on $(t,T)$ for $T\subseteq R$ and zeros elsewhere. Their inner product equals \eqref{matrix} by Lemma~\ref{support}. Since $|c_t(T)|\le 2^{|T|}$, the squared norms are at most $|\calT|5^s$ and $2^k$, respectively. In particular
\begin{equation}\label{mcup}
 \mc(W_{A,n,k})\le \sqrt{|\calT|5^s 2^k}.
\end{equation}

\paragraph{Bounded dimension.}
The preceding vectors have many possible coordinates as $n$ grows. Instead encode $R$ by the $k$-tuple $r$ of its names padded with zeros. For $i\in S$ put
\[
 d_i(r)=1+(2s+1)\prod_{j=1}^k(i-r_j)^2,\qquad p_i(r)=1/d_i(r).
\]
Include each $i$ independently in $U$ with probability $p_i(r)$. Names in $R\cap S$ are included surely. For others integrality gives $p_i\le1/(2s+2)$. Thus $\Pr[U\ne R\cap S]\le s/(2s+2)<1/2$, so $\E f_t(U)$ has the required strict sign. Clearing the positive denominator gives
\begin{equation}\label{signpoly}
 P_{w,t}(r)=\left(\prod_{i\in S}d_i(r)\right)\E f_t(U)
 =\sum_{U\subseteq S} f_t(U)\prod_{i\in S\setminus U}(d_i(r)-1).
\end{equation}
This symmetric polynomial has total degree at most $2ks$ and individual degrees at most $2s$. Its monomial orbits correspond to multisets of $k$ exponents from $\{0,\ldots,2s\}$. Pair row coefficients with column evaluations of the orbit sums in one block per test, activating only the requested block. Thus
\[
 \sr(W_{A,n,k})\le |\calT|\binom{2s+k}{k}.
\]
The coefficients can grow with $n$. The norm bound \eqref{mcup} uses a separate realization.

\newpage\subsection{The obstruction}
Write $I_m$ for the $2^m$-by-$m$ matrix of all sign vectors, with columns indexed by positions.
\begin{lemma}[Indexing]\label{index}
For $m\ge1$, $\sr(I_m)=m$, $\mc(I_m)=\sqrt m$ and $\cost(I_m)\ge(\bits)m$.
\end{lemma}
\begin{proof}
In any strict sign realization a nonzero column dependence $\lambda$ is impossible. Choose the row matching $\operatorname{sign}(\lambda_j)$ on all nonzero coefficients. The weighted sum there is strictly positive. For the margin upper bound take the sign rows themselves and coordinate unit vectors. For the reverse bound let $A,B$ be the maximal row and column vector norms. For a uniform random sign row $\sigma$,
\[
 m\le \E\left\langle u_\sigma,\sum_j\sigma_j v_j\right\rangle
 \le A\left(\E\left\|\sum_j\sigma_j v_j\right\|^2\right)^{1/2}
 =A\left(\sum_j\|v_j\|^2\right)^{1/2}\le AB\sqrt m.
\]
Finally, for independent fair bits $X$, public tape $C$ and message $Z$, knowing $Z,C$ and the decoder's error bit determines $X_j$. Hence $H(X_j\mid Z,C)\le H_2(\eps)$, where $H_2(p)=-p\log p-(1-p)\log(1-p)$ with $0\log 0=0$. Subadditivity gives
$|Z|\ge H(Z\mid C)\ge I(X;Z\mid C)\ge m(\bits)$, with $|Z|$ the bit width.
\end{proof}

For comparison, $I_m^\top I_m=2^m\mathrm{Id}_m$. Forster's spectral bound \cite{forster} gives $\sqrt{2^m m}/\|I_m\|_{\rm op}=\sqrt m$ for sign-rank. The full set of sign patterns is what raises this to $m$.

\begin{proof}[Completion of Theorem~\ref{main}]
If \eqref{da} fails, choose an idempotent $e$ and $x=x_1\cdots x_h$ with $e x e\ne e$, where $e=a_j x_j b_j$ for every $j$. Concatenate representative words for these factorizations to obtain $u$ of image $e$. Keeping only the $x_j$ factors gives a subsequence $v$ of image $x$. Since the transformations differ, some reachable state $q=q_0\cdot w_0$ satisfies $q e\ne q e x e$. Choose one test distinguishing the pair.

Reserve tag $n$ as a guard, meaning only that our chosen columns never delete it. Begin with guarded $w_0 u$. For each bit $i\le n-1$ append two copies of $u$, the second guarded. In the first copy guard everything for bit zero. For bit one give tag $i$ exactly to the positions outside the chosen copy of $v$, guarding the rest. Deleting $\{i\}$ leaves every other block of image $e$ and produces $q e$ or $q e x e$ according to bit $i$. This realizes $I_{n-1}$ up to row order. If a continuation is needed, give its letters the guard tag and append them to every history. The resulting two outputs are different, so recovering the output also recovers the bit. Lemma~\ref{index} and the three upper bounds prove the theorem.
\end{proof}

The simultaneous lower orders are attained for parity at $k=1$, by storing the $n$ source parities and using the trivial $n+1$ column bounds for a single readout. For larger budgets the universal floors can be exceeded. Even for an aperiodic example, consider detecting adjacent $AB$ over $\{A,B,C\}$. Give each $k$-subset $T$ of the unguarded names a block $AC^kB$, guarding its endpoints. For bit one assign the separators bijectively to $T$, otherwise guard them. A size-$k$ deletion exposes $AB$ precisely for its own bit one. No boundary creates $AB$. This embeds $I_{\binom{n-1}k}$ for $n>k$. The three states (start, pending $A$, found) are ordered so that every letter acts by a nondecreasing map, whose powers stabilize. This also proves aperiodicity.

\newpage\section{Group products at arbitrary budgets}
We now ask for an element of a finite group $G$, with no extra test. The alphabet may be any generating set, since in a finite group inverses are positive powers. A word for one element can be given one common tag. Let $\prof$ be the set of tuples of products after every deletion in $\calD_{n,k}$, and put $N_G(n,k)=|\prof|$. Concatenation multiplies profiles coordinatewise. Reversing the word and inverting its letters realizes the inverse profile. Hence $\prof$ is a subgroup of $G^{\calD_{n,k}}$.

\begin{theorem}[Information in group profiles]\label{entropy}
For every finite group, $1\le k\le n$ and $0\le\eps<1/2$,
\begin{equation}\label{groupbounds}
 (\bits)\log N_G(n,k)\le\cost(G;n,k)\le\lceil\log N_G(n,k)\rceil.
\end{equation}
The same bounds hold for online storage. With $\gamma_1=G$, $\gamma_{r+1}=[\gamma_r,G]$, the exact count is
\begin{equation}\label{count}
 N_G(n,k)=|\gamma_{k+1}|^{\one_{\{k<n\}}}
 \prod_{r=1}^k|\gamma_r|^{\binom nr}.
\end{equation}
\end{theorem}

\subsection{Coset entropy}
Choose a uniform $X\in\prof$ and a fixed representative history for each tuple. Order the coordinates arbitrarily. Let $K_j$ be the subgroup trivial in the first $j$ coordinates, with $K_0=\prof$, and $d_j=|\pi_j(K_{j-1})|$ for the $j$th coordinate projection. Given any feasible prefix $X_{<j}=a$, the fiber is a left coset $xK_{j-1}$. Projection onto coordinate $j$ has fibers of size $|K_j|$, hence $X_j$ is uniform on a known coset of size $d_j$. In particular $\sum_j\log d_j=\log|\prof|$.

Fix this prefix and the query $j$. The representative histories were fixed before drawing public coins $C$. Worst-case error per history and query therefore gives error at most $\eps$ averaged over this conditional population and the coins. Conditioned on $Z,C$ we do \emph{not} assume uniformity or a pointwise error guarantee. With the prefix available, replace decoder outputs outside the coset by a fixed member. This cannot increase error. When $d_j=1$ the conditional entropy vanishes. Otherwise writing $p_a\le\eps$ for the resulting conditional error, the error indicator gives Fano's bound \cite{ct}
\begin{align*}
 H(X_j\mid Z,C,X_{<j}=a)
 &\le H_2(p_a)+p_a\log(d_j-1)\\
 &\le H_2(\eps)+\eps\log(d_j-1)
 \le H_2(\eps)\log d_j .
\end{align*}
Indeed on success the value is known and on failure at most $d_j-1$ values remain. The last step uses concavity $H_2(\eps)\ge2\eps$ on $[0,1/2]$ and $\log(d-1)\le 2(\log d-1)$ for $d\ge2$, equivalent to $(d-2)^2\ge0$. Thus there is no loss involving the ambient alphabet size.

Averaging over prefixes and summing by the chain rule yields
\[
 |Z|\ge I(X;Z\mid C)\ge
 \sum_{j:d_j>1}\bigl[\log d_j-H_2(\eps)-\eps\log(d_j-1)\bigr]
 \ge(\bits)\log|\prof|.
\]
For the upper bound index the current profile. Multiplication by the next tagged letter gives a well-defined update on indices. This counts bits, without a claim of efficient indexing. Distinct profiles require distinct exact messages, so the upper endpoint is exact at zero error. The information lower bound works for any subgroup of a finite direct product queried one coordinate at a time.

\newpage\subsection{A normal form on the deletion ball}
We give a proof of the count from \cite{exact} which makes the extra factor in \eqref{count} explicit. For $\varnothing\ne S\subseteq[n]$ write $F_S(g)$ for the function equal to $g$ if $S\cap R=\varnothing$ and $1$ otherwise. Write $F_\varnothing(g)$ for the constant function. Use $[x,y]=x^{-1}y^{-1}xy$ for commutators in this section.

\begin{lemma}\label{mask}
For nonempty $S$, $F_S(g)$ is realizable for every $g\in\gamma_{|S|}$. Moreover $[\gamma_a,\gamma_b]\subseteq\gamma_{a+b}$.
\end{lemma}
\begin{proof}
For the first assertion induct from singleton letters, using
$[F_S(g),F_T(h)]=F_{S\cup T}([g,h])$ with $T$ a fresh singleton. Products of these commutators generate the required subgroup.

For completeness, the lower central terms are normal and descending by induction. Prove the inclusion by induction on $b$ simultaneously for all $a$, the case $b=1$ being the definition. For $b>1$ work modulo $\gamma_{a+b}$. If $x\in\gamma_a$, $y\in\gamma_{b-1}$, $z\in G$, conjugation by $x$ sends $y$ to $y c$ with $c\in\gamma_{a+b-1}$ central, and $z$ to $z d$ with $d\in\gamma_{a+1}$. By induction $d$ commutes with $\gamma_{b-1}$, including $y$ and $z^{-1}yz$. Hence $[y c,z d]=[y,z]$. This proves that $x$ centralizes the generators of $\gamma_b$ in the quotient.
\end{proof}

\begin{proposition}\label{normal}
Put $H=\gamma_{k+1}$ and $D_k=|\calD_{n,k}|$. Modulo $H$, each profile has a unique representation as an ordered product of $F_S(\bar g_S)$ for $1\le |S|\le k$, with $\bar g_S\in\gamma_{|S|}/H$, in increasing size and any fixed tie order. Every choice occurs. The kernel of coordinatewise reduction has order $|H|^{D_k-\one_{\{k=n\}}}$.
\end{proposition}
\begin{proof}
Work first in $G/H$. The mask subgroups multiply in the specified order to a subgroup. Each earlier subgroup normalizes the subgroup generated by later ones. Indeed a cross commutator belongs to the union mask by Lemma~\ref{mask}, which is at least as late as the later factor, or is trivial if the union has size above $k$. Starting at the last factor and adjoining one subgroup at a time proves the assertion. The product contains all tagged letters, and Lemma~\ref{mask} realizes each factor.

We use an elementary interpolation fact valid over any additive abelian group. The functions $\prod_{i\in S}(1-x_i)$, $|S|\le k$, in deletion indicators $x_i=\one_{\{i\in R\}}$ give unique expansions on the ball, with the empty product included. Indeed the ordinary squarefree monomials $\prod_{i\in S}x_i$ give a triangular evaluation matrix with diagonal one in increasing size order. Changing variables by $x_i\mapsto1-x_i$ is an involution with integer coefficients preserving the degree bound.

Compare two equal ordered products, lifting their coefficients to $G$. Suppose corresponding coefficients agree modulo $\gamma_r$, initially automatic for $r=1$. Modulo $\gamma_{r+1}$ their discrepancies are in the central abelian group $\gamma_r/\gamma_{r+1}$, so they can be moved past all factors. The resulting sum of retained masks is zero at every query. Interpolation makes each discrepancy zero. Induction through $r=k$ gives uniqueness modulo $H$.

For the kernel, if $k<n$ take $k+1$ names $B$. For $h\in H$, multiply $F_S(h^{(-1)^{|S|+1}})$ over nonempty $S\subseteq B$. These factors are available by Lemma~\ref{mask}. The result is constant $h$ because $B\setminus R$ is nonempty and the alternating exponent sum is one. Therefore all masks through degree $k$, including the constant, are available with coefficients in $\langle h\rangle$. Interpolate in this cyclic group to isolate $h$ on any one coordinate. Multiplying single-coordinate functions realizes all $H$-valued tuples.

If $k=n$, deletion of all names forces the identity. Conversely to isolate $h$ at any other coordinate $R_0$, use the exponent
$\prod_{i\notin R_0}(1-x_i)\prod_{i\in R_0}x_i$. Expanding each $x_i=1-(1-x_i)$ uses only nonempty retained masks since $R_0\ne[n]$. All are available with powers of $h$. This proves the kernel assertion.
\end{proof}

Multiplying the kernel size by $\prod_{r=1}^k(|\gamma_r|/|H|)^{\binom nr}$ proves \eqref{count} and completes Theorem~\ref{entropy}. In particular a nontrivial perfect group gives $(2^n-1)\log |G|$ exact information bits at $k=n$. For growing budgets the truncated binomial sum must be retained. The familiar $\Theta_{G,k}(n^k)$ law when $\gamma_k\ne1$ is a fixed-$k$ statement.

\newpage\section{Quaternion signs and quadratic interpolation}
Let $Q_8=\{\pm1,\pm\ii,\pm\jj,\pm\kk\}$, with $\ii^2=\jj^2=\kk^2=-1$ and $\ii\jj=\kk=-\jj\ii$. Positive axes alone generate the group. Use coordinates $(-1)^s\ii^b\jj^a$, with bits in $\F_2$. For an ordinary product the output sign is $(-1)^s$ in this fixed basis. Multiplication adds the two basis vectors and replaces the sign bit by
\begin{equation}\label{cocycle}
 s+s'+bb'+aa'+ab'.
\end{equation}
The last term moves $\ii^{b'}$ past $\jj^a$ and the other two count equal-axis squares. Right multiplication on the eight group elements gives exactly eight distinguishable states for full output. Even the sign alone distinguishes them with suffixes, since the linear form in $(b',a')$ in \eqref{cocycle} has coefficients $(b+a,a)$, an invertible function of $(b,a)$.

\begin{theorem}[Exact geometry of the sign readout]\label{quat}
Let $n\ge2$, $D=1+n+\binom n2$, and let $V$ have rows all histories and columns only $R\in\calD_{n,2}$, reporting the sign of the ordinary product. Then
\[
 \sr(V)=D,\qquad \mc(V)=\sqrt D,\qquad
 (\bits)(D-1)\le\cost(V)\le D-1 .
\]
There are exactly $2^{D-1}$ distinct rows. Adjoining their negatives gives all $2^D$ rows.
\end{theorem}
\begin{proof}
Put $y_i=1-x_i$, the indicator that source $i$ survives. An event has coordinates multiplied by its $y_i$. By \eqref{cocycle} the accumulated basis bits are linear and the sign bit is a polynomial of degree at most two with zero constant term in $y$, using $y_i^2=y_i$. Conversely two $\ii$ letters at source $i$ realize $(-1)^{y_i}$. A commutator of $\ii$ at $i$ and $\jj$ at $j$ realizes $(-1)^{y_i y_j}$, because deleting either source cancels the other pair. Inverses can be replaced by three same-tag copies. The gadgets are central at every query, so concatenation adds their sign bits without cross terms.

The interpolation argument of Proposition~\ref{normal} over $\F_2$ shows that evaluation on the radius-two ball has rank $D$ including the constant, hence rank $D-1$ without it. A global sign flip adds precisely this missing constant. There is no permanently available tag in the model, so we adjoin the negatives only for the geometric calculation. Both measures are unchanged, and Lemma~\ref{index} gives the equalities.

For communication choose $D-1$ independent columns of the binary monomial evaluation matrix with the constant row omitted. The projected sign rows realize $I_{D-1}$ without adjoining anything. Sending the coefficients gives the one-way upper bound.
\end{proof}

The distinct-row matrix is rectangular, with exponentially many rows in its column count. Its sign-rank to margin ratio $\sqrt D$ does not give a bound of this strength for square Hadamard matrices. Also the coefficient message for a sign query alone need not update online. For full products $[\ii,\jj]=-1$ and the quotient by $\{\pm1\}$ is abelian, so $\gamma_2=\{\pm1\}$ and $\gamma_3=1$. Theorem~\ref{entropy} gives $3n+\binom n2$ exact bits at budget two, an online upper bound for signs as well. Thus even the sign requires quadratic randomized space.

\section{What changes under a first-occurrence gate?}
For a word of signed axes let $F(w)$ keep the first letter of each axis, ignoring sign when testing novelty. Write $P(w)$ for ordinary multiplication and $P_F(w)=P(F(w))$. The output here is the full signed quaternion. Source withdrawal filters the raw word \emph{before} applying $F$. We also consider the restriction to positive axes.

\begin{theorem}[Minimal ordinary state]\label{states}
The positive and signed machines for $P_F$ have respectively $12$ and $15$ Myhill--Nerode classes. Each requires precisely four bits. Both transition monoids belong to $\DA$.
\end{theorem}
\begin{proof}
With seen flags $f_\ii,f_\jj,f_\kk$ the basis is determined by
\[
 a=f_\jj\oplus f_\kk,\qquad b=f_\ii\oplus f_\kk .
\]
This follows by addition modulo the center. Store only the three flags and $s$. On a fresh axis $u$ of sign bit $\nu$, set its flag and add $\nu\oplus f_{v}$ to $s$, where $v$ follows $u$ in the cycle $\ii,\jj,\kk,\ii$. Substitution into \eqref{cocycle} gives these three updates, and a repeated axis does nothing.

The empty mask has one sign. Positive singletons have one sign each, each pair has two by swapping order, and the triple has two by swapping its first two letters. This gives $1+3+6+2=12$. Signed input permits both signs for every nonempty mask, giving $1+2\cdot7=15$. Distinct outputs distinguish prefixes immediately. At equal output but unequal masks, append an axis in their symmetric difference. One state stays put and the other multiplies by a nonidentity unit. These are distinguishing suffixes, proving minimality.

Finally every word acts idempotently since a second pass sees only old axes. More directly, the set of axes of a transformation is recovered by applying it to the empty state, and composition takes unions. Each divisor of $e$ thus uses only axes of $e$, so it acts trivially after $e$. This proves \eqref{da}.
\end{proof}

\subsection{Reversal and the order of acceptance}
For any word of signed axes,
\begin{equation}\label{reversal}
 P(\rev w)=(-1)^{|w|}P(w)^{-1},
\end{equation}
since every letter has inverse its negative. In particular this holds for the accepted word $F(w)$ with length $|F(w)|$. For raw reversal write $L(w)$ for the subsequence of \emph{last} occurrences in their original order. Then
\[
 P_F(\rev w)=(-1)^{|L(w)|}P(L(w))^{-1}.
\]
Indeed $F(\rev w)=\rev L(w)$. Neither replacing $L$ by $F$ nor applying \eqref{reversal} directly to $P_F$ is valid in general. For $\ii\jj\ii$ both gated outputs equal $\kk$, whereas reversing the accepted pair gives $-\kk$. For $\ii\ii$ the raw-length formula would predict $-\ii$ instead of $\ii$.

\begin{proposition}[A balanced test]\label{balanced}
Among the $17\,153\,136$ positive words with six copies of each axis, ordinary reversal never changes the product. Gated reversal changes it for exactly $8\,587\,164$ words.
\end{proposition}
\begin{proof}
The ordinary basis is trivial and the length even, so \eqref{reversal} applies with central product. For the gate the two accepted permutations give different signs exactly when their parities differ. Here is an integer recurrence for the count. Keep multiplicities $c$ and two lists $u,v$ giving first appearance order and reverse last appearance order. Start with weight one on $(0,(),())$. For each $a$ with $c_a<6$, add the current weight to
\[
 (c+e_a,\ u\text{ with }a\text{ appended if absent},\ a\text{ followed by }v\text{ with }a\text{ removed}).
\]
By induction each prefix contributes once. At $(6,6,6)$, fixing $u=\ii\jj\kk$ and denoting the axes by $1,2,3$ gives
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
$v$ & $123$ & $132$ & $213$ & $231$ & $312$ & $321$\\
\midrule
Count & $382\,200$ & $458\,640$ & $394\,549$ & $522\,731$ & $522\,731$ & $578\,005$\\
\bottomrule
\end{tabular}
\end{center}
The three odd columns, times six by relabeling, give the numerator. The total is $18!/(6!)^3$.
\end{proof}

\newpage\subsection{Tight storage at all budgets}
\begin{theorem}[First-occurrence withdrawal]\label{gate}
For $1\le k\le n$, full gated output on either alphabet has deterministic cost $\Theta(k\log(n+1))$ and public-coin cost $\Theta_\eps(k\log(k+1))$ for fixed $0<\eps<1/2$. These bounds hold for both one-way messages and streaming summaries. For signed inputs even the sign readout has the same orders.
\end{theorem}
\begin{proof}
\emph{Exact records.}
For each axis keep the earliest events of its first $k+1$ distinct sources, or all distinct sources if fewer. Store the source, sign and relative order across the three lists. On arrival append only for a new source on a nonfull list. At most $3(k+1)$ records are appended over the entire run, so their insertion ranks suffice in place of absolute timestamps. After deleting $R$, scan each list to its first surviving record. If the list filled, at least one of its distinct sources survives. Otherwise the list covers every possible first survivor. Order the at most three winners by rank and multiply. This reconstructs the flags too.

The scans use at most $3(k+1)$ membership tests and constant additional work, hence $O(k)$ time with unit-cost membership, or expected $O(k)$ including construction of a hash set on the query names in the usual word RAM. The bit bound is $O(k\log(n+1))$ since $k\le n$. Absolute timestamps would introduce an unnecessary dependence on stream length.

\emph{Deterministic lower bound.}
For signed input use a list of $k$ distinct names on axis $\ii$, with alternating signs ending negative. Two different lists agree up to a first disagreement. Delete their common prefix and the next name of the first list. The second list still shows its next sign, while the first shows the opposite sign or, at the last position, the positive identity. The query has size at most $k$. For positive input alternate axes $\ii,\jj$ instead. The first surviving axes differ unless one word is empty. With two axes present their order is read from the sign of $\pm\kk$, and with one present the output is that axis. Thus the full outputs differ in every case.

There are $(n)_k=n(n-1)\cdots(n-k+1)$ lists. For $n\ge2$ the first $\lceil k/2\rceil$ factors are at least $(n+1)/2$, giving $\log(n)_k=\Omega(k\log(n+1))$. For $n=1$ use the empty word and one event with a different output.

\emph{Randomized upper bound.}
Use the same records on public bucket names, with $L=\lceil3k/\eps\rceil$ buckets. For each query protect the first surviving event of each axis, at most three in all. Unless one of their names collides with a deleted name, deleting all queried buckets preserves all first survivors and their order. The union bound gives error at most $3k/L$. This costs $O(k\log(k/\eps+1))$ bits including relative ranks. Public access to the random map is part of the model.

\emph{Randomized lower bound.}
For $k\ge4$ put $m=2^{\lfloor\log(k/2)\rfloor}$ and $\ell=\log m$. Use $m$ data names and $m-1$ anchor names, all distinct and fixed in advance. The anchors in a fixed order delimit $m$ slots numbered $0$ through $m-1$. Independently place each data name $i$ once in a slot $X_i$ specified by $\ell$ fair bits, breaking ties by name. Data letters are $+\ii$ and anchors are $-\ii$. To ask whether $X_i<t$, retain just $i$ and the anchor between slots $t-1$ and $t$, deleting all other used names. Only $2m-3\le k$ deletions are needed. The gated sign is positive precisely for $X_i<t$. For positive input use anchors $+\jj$ instead, so the two orders give $\kk$ and $-\kk$.

Given the more significant bits of $X_i$, the midpoint $t$ of the remaining dyadic interval is an available anchor. The comparison recovers the next bit. In the entropy chain rule order the names, then the bits of each name most significant first. For every fixed prefix the query is fixed, and for every completion its error over the public coins is at most $\eps$. As in Lemma~\ref{index} the conditional entropy of the bit given the prefix, tape and message is at most $H_2(\eps)$. Consequently at least $(\bits)m\ell$ bits are necessary. Since $m>k/4$ this is $\Omega_\eps(k\log(k+1))$. For smaller budgets a single pair of histories with distinct answers rules out a zero-bit message.
\end{proof}

\newpage\paragraph{Interpretation.}
At $k=2$ the ordinary product stores three live bits but exposes a quadratic number of independent binary answers. The four-bit rule retains only first occurrences and needs at most nine candidate events. Its exact summary must still identify sources, while a per-query public-coin summary can use a constant number of bits. The lower bound with anchors explains why this latter constant cannot stay uniform as $k$ grows.

\section{Reproducibility and limits}
The accompanying standard-library program \texttt{verify\_paper.py} constructs finite withdrawal matrices by closure under tagged letters. It checks protection examples, the two geometric certificates, guarded indexing, profile kernels and quadratic interpolation by exact arithmetic. It independently minimizes the gated machines, counts balanced reversals and compares record queries with direct filtering. It also checks the ordered-list and anchor encodings. These computations test the finite constructions. The proofs above establish the unbounded statements.

The error model is essential. A summary required to be correct on every query simultaneously with high probability must encode much more information in some cases. For instance, for a uniform choice among $N$ distinct rows, each fixed tape with $b$ message bits can reconstruct at most $2^b$ entire rows. Thus simultaneous success $1-\eps$ requires $b\ge\log N+\log(1-\eps)$. This restores the deterministic order for the ordered lists of Theorem~\ref{gate}. The distinction is already visible at one deletion.

\end{document}